\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm]{geometry}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{listings}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Holomorphy for homogeneous polynomials with ordinary singularities},pdfauthor={Jason Turner}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Pj}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\OO}{\mathcal O}
\newcommand{\mm}{\mathfrak m}
\newcommand{\ac}{\operatorname{ac}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\SAT}{\mathcal H}
\title[Holomorphy for homogeneous polynomials]{Holomorphy for homogeneous polynomials\newline with ordinary singularities}
\author{Jason Turner}
\date{November 26, 2026}

\begin{document}
\begin{abstract}
We prove a vanishing theorem for twisted Igusa integrals of homogeneous
polynomials whose projective hypersurfaces are reduced and have only
isolated ordinary multiple points. Under Denef's monodromy exclusion,
the integrals on the integer polydisc and its origin residue class vanish
outside finitely many places, uniformly in the character. We also compute
the integral on every residue class.
\end{abstract}
\maketitle

\section{Introduction}

Let $F\subset\C$ be a number field, fix an algebraic closure
$\overline F\subset\C$, and let $f\in F[x_1,\ldots,x_n]$ be nonconstant.
For a nonarchimedean completion $K$ of $F$, choose a uniformizer $\pi$
and write $R=\OO_K$, $\mm=\pi R$, and $k=R/\mm$, with
$\#k=q$. Normalize the valuation $v_K:K^\times\to\Z$ by $v_K(\pi)=1$,
put $|z|=q^{-v_K(z)}$, and define
$\ac(z)=\pi^{-v_K(z)}z$ for $z\ne0$.
For a continuous finite-order character $\chi:R^\times\to\C^\times$,
consider the twisted Igusa integrals
\begin{align}
 Z_f(\chi,s)&=\int_{R^n}\chi(\ac f(x))|f(x)|^s\,dx,\label{eq:Zdef}\\
 Z_{f,0}(\chi,s)&=\int_{\mm^n}\chi(\ac f(x))|f(x)|^s\,dx.\label{eq:Z0def}
\end{align}
Additive Haar measure gives $R$ volume $1$; products carry the product
measure. The integrand is set equal to zero on $f^{-1}(0)$, and initially
$\Re(s)>0$. For integral polynomials and points, a bar denotes reduction
modulo $\mm$. Igusa proved that these integrals extend meromorphically
as rational functions of $T=q^{-s}$ \cite{Igusa}. We also use $T$ as the
argument of this rational continuation. The integrals encode weighted
counts of solutions of congruences; Denef's report
\cite[Sections 1--3]{DenefReport} explains this arithmetic interpretation
and the formulas obtained from embedded resolution.

For a component $E_i$ of the total transform in an embedded resolution
$h$, let $N_i$ be its multiplicity in $\operatorname{div}(f\circ h)$
and let $\nu_i-1$ be its multiplicity in
$\operatorname{div}(h^*(dx_1\wedge\cdots\wedge dx_n))$.
For a residue-field character of order $d$, the good reduction formula
has denominator factors
\[
 1-q^{-\nu_i}T^{N_i}\qquad(d\mid N_i).
\]
Thus divisibility of the resolution multiplicities controls the possible
poles. Denef's holomorphy conjecture replaces this resolution-dependent
condition by one expressed through local monodromy.

For $a\in f^{-1}(0)(\C)$, let $M_{f,a}$ be the local Milnor fibre,
with the action of a counterclockwise generator of the punctured target
disc. Write $\operatorname{Eig}(f,a)$ for the eigenvalues on
$\bigoplus_j H^j(M_{f,a},\C)$, including $H^0$.
They are roots of unity. We use $\ord(\lambda)$ for the multiplicative
order of a root of unity and $\ord\chi$ for the order of a finite-order
character. For an integer $d\ge1$, set
\begin{equation}\label{eq:SAT}
 \SAT_f(d):\qquad
 d\nmid\ord(\lambda)
 \quad\text{for every }a\in f^{-1}(0)(\C)
 \text{ and every }\lambda\in\operatorname{Eig}(f,a).
\end{equation}
Denef formulated the conjecture in
\cite[Conjecture 4.4.2]{DenefReport}: outside finitely many places of $F$,
$\SAT_f(\ord\chi)$ implies holomorphy of both \eqref{eq:Zdef} and
\eqref{eq:Z0def} on $\C$. This divisibility condition excludes all
eigenvalue orders that are multiples of $d$. The constant class in
$H^0$ has eigenvalue $1$, so $\SAT_f(d)$ implies $d>1$.

The relation between resolution and monodromy is expressed by
A'Campo's formula \cite{ACampo}, whose exponents are Euler
characteristics of resolution strata. Denef connected these strata
with arithmetic character sums in \cite{DenefEuler}.
His non-contribution theorem, stated also in
\cite[Section 4.6]{DenefReport}, applies to a proper divisor whose
multiplicity is divisible by $d$ and which meets no other such divisor.
If its open stratum has Euler characteristic zero, its contribution to
the twisted integral vanishes. The cohomological proof in
\cite[Section 5]{DenefDegree} embeds the relevant compactly supported
cohomology into generalized local monodromy eigenspaces. A separate result of that
paper, Theorem 1.2, gives strictly negative degree in $T$ for the origin
integral of a residue-field character when local monodromy at the origin
has no eigenvalue of the
exact character order. The non-contribution and degree theorems control
the local terms and the final radial expression, respectively.

Veys proved holomorphy for plane curves in \cite{Veys}.
He subsequently extended the non-contribution argument to certain
connected unions of exceptional divisors
\cite[Theorem 5.11]{VeysEuler}.
Denef and Veys proved a Thom--Sebastiani theorem: holomorphy for a
polynomial in $n-1$ variables implies holomorphy after adding $x_n^k$
for $k\ge3$, with further results for $k=2$
\cite[Theorem 3.1 and Remarks 3.2--3.3]{DenefVeys}.

For homogeneous polynomials, Rodrigues and Veys introduced the
corresponding projective integral and related it to the affine integral
\cite[Section 3]{RV}. They proved the conjecture when the Euler
characteristic of the projective complement is nonzero
\cite[Theorem 2.2]{RV}, and for all homogeneous polynomials in three
variables \cite[Theorem 3.7]{RV}. Their projective reduction
\cite[Theorem 3.5]{RV} applies in every dimension. Once the projective
integral is constant, homogeneity gives a radial denominator and
Denef's degree theorem forces the constant to vanish. Later,
Castryck, Ibadula and Lemahieu proved arithmetic holomorphy for
Newton nondegenerate surface singularities \cite{CIL}.
Veys surveys these results and their relation to the monodromy
conjecture in \cite[Section 6.1]{VeysSurvey}.

\begin{definition}\label{def:ordinary}
A singular point of a reduced hypersurface in a smooth $r$-dimensional
variety is an \emph{ordinary multiple point of multiplicity $m$} if,
in local coordinates centred there, its equation has the form
\[
 g(y)=g_m(y)+g_{m+1}(y)+\cdots,\qquad m\ge2,
\]
where $g_j$ is homogeneous of degree $j$, $g_m\ne0$, and
$\{g_m=0\}\subset\Pj^{r-1}$ is a smooth hypersurface of degree $m$.
\end{definition}

The ordinary-point case below follows from Denef's non-contribution
theorem and the projective reduction of Rodrigues and Veys.
Blowing up the ordinary points in the projective coordinate charts
gives pairwise disjoint proper
exceptional divisors, while the strict transform has multiplicity $1$.
For $d>1$, each exceptional divisor whose multiplicity is divisible by
$d$ therefore satisfies Denef's isolation condition. A'Campo's formula
and \eqref{eq:SAT} force its open stratum to have Euler characteristic
zero, so its contribution vanishes. This also specializes
\cite[Theorem 5.11]{VeysEuler} to a single exceptional divisor.
We give a direct proof by calculating the local character sums, the
integrals on residue classes, and the remaining radial term.

\begin{theorem}\label{thm:main}
Let $n\ge3$ and let $f\in F[x_1,\ldots,x_n]$ be homogeneous of degree
$D\ge1$. Assume that $f$ is squarefree over $\overline F$ and that
the projective hypersurface
\[
 X=\operatorname{Proj}\bigl(F[x_1,\ldots,x_n]/(f)\bigr)
 \subset\Pj_F^{n-1}
\]
has only isolated ordinary multiple points after extension to
$\overline F$. There is a finite set $S$ of nonarchimedean places of
$F$ such that the following holds for every $K=F_v$, $v\notin S$.
For every continuous finite-order character $\chi:R^\times\to\C^\times$
with $\SAT_f(\ord\chi)$,
\begin{equation}\label{eq:mainzero}
 Z_f(\chi,s)=Z_{f,0}(\chi,s)=0.
\end{equation}
For $a\in k^n$, let $Z_{f,a}$ denote the integral over the residue
class reducing to $a$. If $\chi$ is induced by a character
$\bar\chi:k^\times\to\C^\times$, then
\begin{equation}\label{eq:residueanswer}
 Z_{f,a}(\chi,s)=
 \begin{cases}
  0,&\bar f(a)=0,\\
  q^{-n}\bar\chi(\bar f(a)),&\bar f(a)\ne0.
 \end{cases}
\end{equation}
If $\chi$ is nontrivial on $1+\mm$, every $Z_{f,a}$ is zero.
In particular all these residue-class integrals are holomorphic.
\end{theorem}

The theorem includes projective complements with Euler characteristic
zero. Section~\ref{sec:geometry} computes the ordinary-point monodromy;
Section~\ref{sec:arithmetic} evaluates the local integrals, including the
even-variable quadratic case. Section~\ref{sec:global} proves the
uniform arithmetic statement by good reduction and radial integration.

\section{Ordinary points and local monodromy}\label{sec:geometry}

Throughout this section $r\ge2$ and $m\ge2$. For a local complex
hypersurface equation $g$ at a zero $b$, let $M_j$ be the monodromy
automorphism of $H^j(M_{g,b},\C)$. We use the convention
\begin{equation}\label{eq:monozeta}
 \zeta_{g,b}(t)=
 \prod_j\det\bigl(1-tM_j\mid H^j(M_{g,b},\C)\bigr)^{(-1)^{j+1}}.
\end{equation}
For an embedded resolution $h$, let $E_i$ run over all irreducible
components of $\operatorname{div}(g\circ h)$, including the strict
transform, and let $N_i$ be their multiplicities. A'Campo's formula
\cite[Th\'eor\`eme 3]{ACampo} reads
\begin{equation}\label{eq:acampo}
 \zeta_{g,b}(t)=
 \prod_i(1-t^{N_i})^{-\chi_c(E_i^\circ\cap h^{-1}(b))},
 \qquad E_i^\circ=E_i\setminus\bigcup_{j\ne i}E_j.
\end{equation}
Here $\chi_c$ is the compactly supported topological Euler characteristic.
For the complex algebraic varieties used below it equals the usual
Euler characteristic. We use this formula for both isolated and
nonisolated singularities.

\begin{lemma}\label{lem:blowup}
One blowup resolves a hypersurface germ with an ordinary multiple point.
The exceptional divisor is $\Pj^{r-1}$ with multiplicity $m$.
The reduced strict transform is smooth, has multiplicity $1$, and meets
the exceptional divisor transversally along the smooth hypersurface
$H=\{g_m=0\}\subset\Pj^{r-1}$.
\end{lemma}

\begin{proof}
In a blowup chart write
$y_1=t$ and $y_i=tz_i$ for $2\le i\le r$. The pullback equation is
\begin{equation}\label{eq:blowupchart}
 g\circ h=t^m\bigl(g_m(1,z)+t g_{m+1}(1,z)+t^2g_{m+2}(1,z)+\cdots\bigr).
\end{equation}
The exceptional divisor is $t=0$. Its intersection with the strict
transform is $g_m(1,z)=0$. At every point of this intersection some
derivative of $g_m(1,z)$ in a $z$ direction is nonzero, by smoothness
of $H$. Thus the parenthesized factor and $t$ form part of a system
of local coordinates. This proves smoothness and transversality near
the exceptional divisor. Let $U$ be a neighbourhood of the compact exceptional fibre on
which these conclusions hold. Properness of $h$ makes the image of the
complement of $U$ closed and disjoint from the centre. Shrink the
original neighbourhood to avoid that image. Away from the exceptional
fibre, $h$ is an isomorphism, so the original hypersurface is smooth
away from the centre there. This gives the embedded resolution. When $r=2$, $H$ consists of $m$ distinct points
of $\Pj^1$; the strict branches meet the exceptional curve at distinct
points. \end{proof}

\begin{lemma}\label{lem:euler}
For a smooth hypersurface $H$ of degree $m$ in $\Pj^{r-1}$,
\begin{equation}\label{eq:euler}
 e(r,m):=\chi_c(\Pj^{r-1}\setminus H)
   =\frac{1-(1-m)^r}{m}.
\end{equation}
For $r,m\ge2$, this number is zero precisely when $m=2$ and $r$ is even.
\end{lemma}

\begin{proof}
Write $h=c_1(\OO_H(1))$ for the hyperplane class on $H$ and
$c(TH)$ for the total Chern class of its tangent bundle.
The Euler sequence restricted to $H$ and the tangent--normal sequence are
\begin{align*}
0&\longrightarrow\OO_H\longrightarrow\OO_H(1)^{\oplus r}
 \longrightarrow T\Pj^{r-1}|_H\longrightarrow0,\\
0&\longrightarrow TH\longrightarrow T\Pj^{r-1}|_H
 \longrightarrow\OO_H(m)\longrightarrow0.
\end{align*}
Multiplicativity of total Chern classes in these sequences gives
\[
 c(TH)=\frac{(1+h)^r}{1+mh}.
\]
The degree of $H$ gives $\int_Hh^{r-2}=m$.
The Chern--Gauss--Bonnet formula therefore gives
\[
 \chi_c(H)=m\sum_{j=0}^{r-2}\binom rj(-m)^{r-2-j}.
\]
Since $\chi_c(\Pj^{r-1})=r$, multiplication by $m$ and the binomial
theorem yield
\begin{align*}
 m\bigl(r-\chi_c(H)\bigr)
 &=mr-\sum_{j=0}^{r-2}\binom rj(-m)^{r-j}\\
 &=mr-\bigl((1-m)^r+rm-1\bigr)
 =1-(1-m)^r.
\end{align*}
This proves \eqref{eq:euler}. If $m\ge3$, then $|1-m|^r>1$.
If $m=2$, the numerator is $1-(-1)^r$, proving the last assertion.
\end{proof}

\begin{proposition}\label{prop:ordinaryspectrum}
Let $f$ and $X$ be as in Theorem~\ref{thm:main}, let $b$ be an
ordinary multiple point of $X$ with multiplicity $m$, and put $r=n-1$. If $e(r,m)\ne0$, a primitive $m$th root of unity occurs
as a local monodromy eigenvalue of $f$ at a nonzero cone point above $b$.
Consequently, under $\SAT_f(d)$ with $d>1$, either $d\nmid m$ or
\begin{equation}\label{eq:exception}
 m=2,\qquad r\text{ is even},\qquad d=2.
\end{equation}
\end{proposition}

\begin{proof}
For a local projective equation $g$ at $b$, Lemma~\ref{lem:blowup}
and \eqref{eq:acampo} give
\begin{equation}\label{eq:ordinaryzeta}
 \zeta_{g,b}(t)=(1-t^m)^{-e(r,m)}.
\end{equation}
Indeed, the fibre of the blowup over $b$ is the exceptional divisor,
and its open stratum is $\Pj^{r-1}\setminus H$. The open strict-transform
strata do not meet that fibre.

To check the assertion for the original homogeneous polynomial, choose
a cone point with one coordinate nonzero. The corresponding coordinates
are $(u,y)$, where $u$ is nonzero and
\[
 f(u,y)=u^Dg(y).
\]
Blow up the smooth centre $\{y=b\}$ in this local product.
Over the chosen cone point the exceptional fibre, its multiplicity,
and its open stratum are exactly those in Lemma~\ref{lem:blowup}.
The factor $u^D$ is a unit throughout this neighbourhood.
A'Campo's formula at this cone point is therefore again
\eqref{eq:ordinaryzeta}.

If $e(r,m)\ne0$, every primitive $m$th root is a zero or pole of
that rational function. By its definition \eqref{eq:monozeta}, the
reciprocal of such a root is an eigenvalue in some cohomological degree;
it also has order $m$. Hence $\SAT_f(d)$ forces $d\nmid m$.
By Lemma~\ref{lem:euler}, the only remaining possibility with $d\mid m$
and $d>1$ is \eqref{eq:exception}.
\end{proof}

\section{Local twisted integrals}\label{sec:arithmetic}

Let $K$ be a nonarchimedean local field of characteristic zero, with
notation as in Section~1. In this section $\chi$ is a nontrivial character
of $k^\times$, inflated to $R^\times$, and $\chi(0)=0$.
We write the same symbol for the two characters.

\begin{lemma}\label{lem:smoothball}
Suppose $h\in R[y_1,\ldots,y_r]$ and $a\in k^r$ satisfy
$\bar h(a)=0$ and $\nabla\bar h(a)\ne0$, where $\nabla$ denotes
the gradient. Then
\begin{equation}\label{eq:smoothzero}
 \int_{a+\mm^r}\chi(\ac h(y))|h(y)|^s\,dy=0.
\end{equation}
Here and below $a+\mm^r$ denotes the residue class, with any integral lift
of $a$ used to write it.
\end{lemma}

\begin{proof}
After renumbering, $\partial h/\partial y_1$ is a unit throughout the
residue class. For fixed $y_2,\ldots,y_r$ in their prescribed residue
classes and any $t\in\mm$, Hensel's lemma gives a unique $y_1$ in its
prescribed residue class with $h(y)=t$. Thus
\[
 y\longmapsto (h(y),y_2,\ldots,y_r)
\]
is a bijective analytic change of coordinates onto
$\mm\times\prod_{i=2}^r(a_i+\mm)$, with Jacobian of absolute value $1$.
The integral in \eqref{eq:smoothzero} equals
\[
 q^{-(r-1)}\int_\mm\chi(\ac t)|t|^s\,dt.
\]
Decomposing $\mm\setminus\{0\}$ into $\pi^jR^\times$, $j\ge1$, gives
\begin{equation}\label{eq:unitorthogonality}
 \int_\mm\chi(\ac t)|t|^s\,dt
 =\sum_{j\ge1}q^{-j}T^j\int_{R^\times}\chi(u)\,du=0,
\end{equation}
since
$\int_{R^\times}\chi(u)\,du=q^{-1}\sum_{c\in k^\times}\chi(c)=0$.
All changes of order are justified by absolute convergence for
$\Re(s)>0$.
\end{proof}

\begin{proposition}\label{prop:shell}
Let $r,m\ge2$, $L\ge m$, and
\[
 g(y)=g_m(y)+g_{m+1}(y)+\cdots+g_L(y)\in R[y_1,\ldots,y_r],
\]
where each $g_j$ is homogeneous of degree $j$, $\bar g_m\ne0$, and
$\{\bar g_m=0\}\subset\Pj_k^{r-1}$ is a smooth hypersurface of degree $m$.
Put
\begin{equation}\label{eq:Sdef}
 S(\bar g_m,\chi)=\sum_{a\in k^r}\chi(\bar g_m(a)).
\end{equation}
Then
\begin{equation}\label{eq:shell}
 \int_{\mm^r}\chi(\ac g(y))|g(y)|^s\,dy
 =q^{-r}S(\bar g_m,\chi)
       \frac{q^{-r}T^m}{1-q^{-r}T^m}.
\end{equation}
\end{proposition}

\begin{proof}
Set $U_r=R^r\setminus\mm^r$. Up to the measure-zero origin,
$\mm^r$ is the disjoint union of $\pi^jU_r$ for $j\ge1$.
For $z\in U_r$, write
\[
 g(\pi^jz)=\pi^{jm}g^{(j)}(z),\qquad
 g^{(j)}(z)=g_m(z)+\pi^jg_{m+1}(z)+\cdots+
               \pi^{j(L-m)}g_L(z).
\]
For every $j\ge1$ the reduction of $g^{(j)}$ is $\bar g_m$.
On a primitive residue class $a+\mm^r$, $a\ne0$, with
$\bar g_m(a)\ne0$, the function $g^{(j)}$ is a unit and contributes
$q^{-r}\chi(\bar g_m(a))$. If $\bar g_m(a)=0$, smoothness of its
projective zero set implies $\nabla\bar g_m(a)\ne0$. Lemma~\ref{lem:smoothball}
makes this residue-class contribution zero. Consequently
\begin{equation}\label{eq:primitiveg}
 \int_{U_r}\chi(\ac g^{(j)}(z))|g^{(j)}(z)|^s\,dz
       =q^{-r}S(\bar g_m,\chi)
\end{equation}
for every $j\ge1$. The zero vector contributes zero to the sum in
\eqref{eq:Sdef}, so adding it causes no change.

Since $\ac(\pi^{jm}w)=\ac(w)$, the change $y=\pi^jz$ contributes
the factor $q^{-rj}T^{mj}$. Summing \eqref{eq:primitiveg} gives
\[
 q^{-r}S(\bar g_m,\chi)\sum_{j\ge1}(q^{-r}T^m)^j,
\]
which is \eqref{eq:shell}. The identity first holds in the convergent
half-plane and then gives its rational continuation.
\end{proof}

\begin{lemma}\label{lem:dilation}
If $G\in k[y_1,\ldots,y_r]$ is homogeneous of degree $m$ and
$d=\ord\chi$ does not divide $m$, then
$\sum_{a\in k^r}\chi(G(a))=0$.
\end{lemma}

\begin{proof}
The image of $\chi$ is cyclic of order $d$, so choose $b\in k^\times$ with
$\chi(b)^m\ne1$. The permutation $a\mapsto ba$ of $k^r$ gives
\[
 \sum_a\chi(G(a))=\sum_a\chi(G(ba))
     =\chi(b)^m\sum_a\chi(G(a)).
\]
The sum is therefore zero.
\end{proof}

\begin{proposition}\label{prop:gauss}
Let $k$ have odd cardinality $q$, let $\eta$ be its quadratic character
extended by $\eta(0)=0$, and let $Q$ be a nondegenerate quadratic form
in $r\ge1$ variables. If $r$ is even, then
\begin{equation}\label{eq:quadraticzero}
 \sum_{a\in k^r}\eta(Q(a))=0.
\end{equation}
More generally, if $Q=\sum_i c_i y_i^2$ after diagonalization and
$r=2h+1$ is odd, the sum is
\begin{equation}\label{eq:quadraticodd}
 \eta\left(\prod_i c_i\right)\eta(-1)^h q^h(q-1).
\end{equation}
\end{proposition}

\begin{proof}
The symmetric bilinear form
\[
 B(x,y)=\frac{Q(x+y)-Q(x)-Q(y)}2
\]
satisfies $B(x,x)=Q(x)$. Some vector $v$ has $Q(v)\ne0$:
otherwise polarization would give $B=0$, contrary to nondegeneracy.
Every vector has the orthogonal decomposition
\[
 y=\frac{B(y,v)}{Q(v)}v+
       \left(y-\frac{B(y,v)}{Q(v)}v\right).
\]
The second summand belongs to $v^\perp=\{w:B(w,v)=0\}$.
If a vector in $v^\perp$ is orthogonal to all of $v^\perp$, it is
orthogonal to the whole space and hence is zero. Thus the restriction
to $v^\perp$ is nondegenerate. Induction gives a diagonalization
$Q=\sum_i c_i y_i^2$ with every $c_i\ne0$.
Choose a nontrivial additive character
$\psi:k\to\C^\times$ and set
\[
 G=\sum_{u\in k^\times}\eta(u)\psi(u).
\]
Then
\begin{align}
 |G|^2
 &=\sum_{u,v\ne0}\eta(u)\eta(v)\psi(u-v)\notag\\
 &=\sum_{a\ne0}\eta(a)\sum_{v\ne0}\psi((a-1)v)\notag\\
 &=(q-1)-\sum_{\substack{a\ne0\\a\ne1}}\eta(a)=q.\label{eq:Gaussnorm}
\end{align}
The inner sum on the second line is $q-1$ for $a=1$ and $-1$
otherwise, by additive character orthogonality.
Changing $u$ to $-u$ also gives $\overline G=\eta(-1)G$, where the
bar denotes complex conjugation. Hence
\begin{equation}\label{eq:Gsquare}
 G^2=\eta(-1)q.
\end{equation}
For $z\ne0$, the substitution $u=tz$ gives
\begin{equation}\label{eq:Fouriereta}
 \eta(z)=G^{-1}\sum_{t\ne0}\eta(t)\psi(tz).
\end{equation}
For $z=0$, both sides are zero by $\sum_{t\ne0}\eta(t)=0$, so
\eqref{eq:Fouriereta} holds for every $z\in k$.
For $b\ne0$, the number of solutions of $x^2=y$ is $1+\eta(y)$;
hence
\begin{equation}\label{eq:squareGauss}
 \sum_{x\in k}\psi(bx^2)
  =\sum_{y\in k}(1+\eta(y))\psi(by)=\eta(b)G.
\end{equation}
Using \eqref{eq:Fouriereta} and then \eqref{eq:squareGauss}, we obtain
\begin{align}
 \sum_{y\in k^r}\eta(Q(y))
 &=G^{-1}\sum_{t\ne0}\eta(t)
              \prod_{i=1}^r\sum_{y_i\in k}\psi(tc_i y_i^2)\notag\\
 &=\eta\left(\prod_i c_i\right)G^{r-1}
              \sum_{t\ne0}\eta(t)^{r+1}.\label{eq:fullGauss}
\end{align}
For even $r$, the final sum is $\sum_{t\ne0}\eta(t)=0$.
For odd $r=2h+1$, it is $q-1$, and \eqref{eq:Gsquare} yields
\eqref{eq:quadraticodd}.
\end{proof}

\begin{corollary}\label{cor:ordinaryzero}
Suppose $g$ satisfies Proposition~\ref{prop:shell}, the residue
characteristic is odd, and $d=\ord\chi>1$. If either $d\nmid m$ or
\eqref{eq:exception} holds, then the integral in \eqref{eq:shell}
vanishes identically.
\end{corollary}

\begin{proof}
Lemma~\ref{lem:dilation} treats $d\nmid m$. In the other case,
$\chi$ is the unique quadratic character of $k^\times$.
Write $\bar g_2(y)=y^{\mathsf t}Cy$, with $C$ symmetric.
Since $\nabla\bar g_2(y)=2Cy$, a nonzero vector in $\ker C$ would give a
singular projective zero of $\bar g_2$. Smoothness therefore makes $C$
invertible, so Proposition~\ref{prop:gauss} applies.
In both cases the coefficient $S(\bar g_m,\chi)$ in
\eqref{eq:shell} is zero.
\end{proof}

\section{Proof of the homogeneous theorem}\label{sec:global}

\subsection{The finite set of places}

Let $\Sigma$ be the reduced singular locus of $X$. It is a finite
reduced $F$-scheme, hence finite \'etale because $F$ has characteristic
zero. Choose a finite set $S$ of places and put $B=\OO_{F,S}$, the ring
of $S$-integers. Clearing denominators in $f$ and in the defining data
of the finite embedded scheme $\Sigma$, and inverting its nonzero
discriminants, gives models
\[
 \Sigma_B\subset X_B\subset\Pj_B^{n-1},
\]
with $f$ integral and $\Sigma_B$ finite \'etale over $B$.
We enlarge $S$ and base-change these models as needed. The notation
$X_k$ and $\Sigma_k$ refers to their fibres over a remaining residue
field $k$.

After a finite splitting extension of $F$,
the resulting centre is a disjoint union of sections in finitely many
affine projective charts. Translate the dehomogenized equation by each
section. All its coefficients of degrees below the corresponding
multiplicity $m_i$ vanish identically. Invert a nonzero degree-$m_i$
coefficient, and the projective tangent equation retains degree $m_i$
in every remaining fibre. Its smoothness is checked on finitely many
affine charts: the equation and the relevant partial derivatives
generate the unit ideal on the generic fibre, and clearing denominators
preserves these identities after a further localization. Inverting the
norms of the finitely many elements used, and excluding the ramified
primes of the splitting extension, gives a finite set of places of $F$
with the same geometric conclusions.

Cover $X_B\setminus\Sigma_B$ by finitely many affine opens
$\operatorname{Spec}C_\nu$ inside projective coordinate charts.
Let $J_\nu\subset C_\nu$ be the relative Jacobian ideal. Smoothness
of the generic fibre gives
\[
 (C_\nu/J_\nu)\otimes_B F=0.
\]
Hence some nonzero element $a_\nu\in B$ belongs to $J_\nu$:
localization sends the class of $1$ to zero, so it is killed by a
nonzero denominator. Inverting $\prod_\nu a_\nu$ makes every one of
these opens fibrewise smooth. Conversely, the preserved Taylor
expansions with $m_i\ge2$ show that all points of $\Sigma_k$ remain
singular. Thus the geometric singular points of $X_k$ are exactly
those of $\Sigma_k$, with the prescribed multiplicities and smooth
tangent hypersurfaces.

Also exclude residue characteristics dividing $2D$ or an ordinary
multiplicity. By the finite \'etale form of Hensel's lemma, reduction
induces a bijection $\Sigma_B(R)\longrightarrow\Sigma_B(k)$.
Thus every residue-field-rational singular point has a unique integral
lift.
In a projective affine chart containing this point, translation by its
integral coordinates gives an equation
\begin{equation}\label{eq:integralgerm}
 g_b(y)=g_m(y)+\cdots+g_L(y)
\end{equation}
with all coefficients in $R$, no terms of degree below $m$, and smooth
reduced projective tangent cone. Thus Proposition~\ref{prop:shell}
applies to its entire singular residue class.

Enlarge $S$ to include the exceptional places in the following theorem.

\begin{theorem}[Denef's degree theorem \cite{DenefDegree}]
\label{thm:DenefDegree}
Let $h$ be a nonconstant polynomial over $F$ with $h(0)=0$.
For all but finitely many completions $K$ of $F$, and every character
$\chi$ induced from $k^\times$, the following implication holds:
if local monodromy of $h$ at $0$ has no eigenvalue of exact order
$\ord\chi$, then
\begin{equation}\label{eq:strictdegree}
 \deg_T Z_{h,0}(\chi,T)<0.
\end{equation}
The degree of a nonzero rational function is numerator degree minus
denominator degree after cancellation; $\deg_T0=-\infty$.
\end{theorem}

This is Theorem~1.2 of \cite{DenefDegree}. It applies to the vertex of
the present affine cone, and \eqref{eq:SAT} implies its exact-order
hypothesis at $0$.

\subsection{Characters and the vertex}

Fix a remaining place and a character $\chi$, suppress $\chi$ in
the zeta notation when convenient, and put $d=\ord\chi$.
Since $\SAT_f(d)$ holds,
$d>1$. If $d\nmid D$, choose $u\in R^\times$ with $\chi(u)^D\ne1$.
The substitutions $x\mapsto ux$ preserve $R^n$, $\mm^n$, and Haar
measure, while multiplying the integrand by $\chi(u)^D$. Consequently
\begin{equation}\label{eq:scalingzero}
 Z_f=Z_{f,0}=0\qquad(d\nmid D).
\end{equation}

Suppose $\chi|_{1+\mm}\ne1$, and put $p=\operatorname{char}k$.
Continuity gives $1+\mm^N\subset\ker\chi$ for some $N$.
The quotients $(1+\mm^j)/(1+\mm^{j+1})$, $j\ge1$, are additive
groups of characteristic $p$, so the image of $1+\mm$ is a nontrivial
finite $p$-group. Since $p\nmid D$,
raising to the $D$th power is an automorphism of that image. We may
therefore choose $u\in1+\mm$ with $\chi(u)^D\ne1$. Multiplication by
$u$ preserves each residue class in $R^n$, so
\begin{equation}\label{eq:wildzero}
 Z_{f,a}=0\quad\text{for every }a\in k^n.
\end{equation}

It remains to treat characters trivial on $1+\mm$; write
$\bar\chi$ for the corresponding nontrivial residue character.
We first examine the nonzero residue classes, for all their orders $d$.

\subsection{Nonzero residue classes}

If $a\in k^n$ and $\bar f(a)\ne0$, the integrand is constant on its
residue class, with absolute-value factor $1$. Thus
\begin{equation}\label{eq:unitclass}
 Z_{f,a}=q^{-n}\bar\chi(\bar f(a)).
\end{equation}
Suppose now $a\ne0$ and $\bar f(a)=0$. Choose $j$ with $a_j\ne0$ and
use coordinates
\[
 x_j=u,\qquad x_i=u y_i\quad(i\ne j).
\]
This is a bijection of the residue class with the product of
$a_j+\mm$ and the projective-coordinate residue class
$b=(a_i/a_j)_{i\ne j}$. Its Jacobian is $u^{n-1}$, a unit. By homogeneity,
$f(x)=u^D f_j(y)$, where $f_j$ is the dehomogenization in this chart.
Since $\chi$ is trivial on $1+\mm$,
\begin{equation}\label{eq:chartintegral}
 Z_{f,a}=q^{-1}\bar\chi(a_j^D)
 \int_{b+\mm^{n-1}}\chi(\ac f_j(y))|f_j(y)|^s\,dy.
\end{equation}

If $b$ is smooth on $X_k$, Lemma~\ref{lem:smoothball} makes the
integral zero. If $b$ is singular, use its lift and the translated
equation \eqref{eq:integralgerm}. Its multiplicity $m$ belongs to a
geometric ordinary point of $X$ in characteristic zero. By
Proposition~\ref{prop:ordinaryspectrum}, the global spectral hypothesis
forces $d\nmid m$ or \eqref{eq:exception}. Corollary~\ref{cor:ordinaryzero}
again makes the integral zero. Therefore
\begin{equation}\label{eq:nonzerozeroclass}
 Z_{f,a}=0\qquad(a\ne0,\ \bar f(a)=0).
\end{equation}

In particular the primitive-annulus integral
\[
 A(T)=\int_{R^n\setminus\mm^n}\chi(\ac f(x))|f(x)|^s\,dx
\]
is the constant
\begin{equation}\label{eq:Aconstant}
 A=q^{-n}\sum_{a\in k^n}\bar\chi(\bar f(a)),
 \qquad\bar\chi(0)=0.
\end{equation}
The added term $a=0$ is zero because $f$ is homogeneous of positive
degree.

\subsection{Radial cancellation}

The change $x=\pi y$ gives
\begin{equation}\label{eq:radial}
 Z_{f,0}(T)=q^{-n}T^D Z_f(T),\qquad
 Z_f(T)=A+Z_{f,0}(T).
\end{equation}
Thus
\begin{equation}\label{eq:radialrational}
 Z_f(T)=\frac{A}{1-q^{-n}T^D},\qquad
 Z_{f,0}(T)=\frac{q^{-n}A T^D}{1-q^{-n}T^D}.
\end{equation}
This is the radial step of \cite[Theorem 3.5]{RV}, with the
primitive-annulus measure used instead of normalized projective measure.
The identities follow from convergent integrals and hence hold as
rational identities.

For $d\nmid D$, \eqref{eq:scalingzero} already proves the assertion.
For $d\mid D$, suppose $A\ne0$. The numerator and denominator of
$Z_{f,0}$ in \eqref{eq:radialrational} are coprime: the numerator has
only the root $0$, and the denominator has nonzero constant term.
Both have degree $D$, so
$\deg_T Z_{f,0}=0$. This contradicts
Theorem~\ref{thm:DenefDegree}, because \eqref{eq:SAT} excludes
eigenvalues of exact order $d$ at the vertex. Hence $A=0$.
Formula~\eqref{eq:radialrational} proves \eqref{eq:mainzero} and the
zero value of the origin residue class. Together with
\eqref{eq:wildzero}, \eqref{eq:unitclass}, and
\eqref{eq:nonzerozeroclass}, this proves every assertion of
Theorem~\ref{thm:main}. \qed

\begin{corollary}\label{cor:finitefield}
Under the hypotheses and at the places of Theorem~\ref{thm:main},
every nontrivial character $\bar\chi:k^\times\to\C^\times$ satisfying
$\SAT_f(\ord\bar\chi)$ obeys
\begin{equation}\label{eq:globalcharsum}
 \sum_{a\in k^n}\bar\chi(\bar f(a))=0.
\end{equation}
For every function $\Phi:k^n\to\C$,
\[
 \int_{R^n}\Phi(\bar x)\chi(\ac f(x))|f(x)|^s\,dx
 =q^{-n}\sum_{\substack{a\in k^n\\\bar f(a)\ne0}}
       \Phi(a)\bar\chi(\bar f(a)),
\]
where $\chi$ is the inflation of $\bar\chi$.
In particular this integral is constant in $s$, and is zero if
$\Phi$ is supported on $\{\bar f=0\}$.
\end{corollary}

\begin{proof}
The finite sum in \eqref{eq:globalcharsum} is $q^nA=0$.
The function $x\mapsto\Phi(\bar x)$ is a finite linear combination of
residue-class indicators. Apply \eqref{eq:residueanswer} term by term.
\end{proof}

\section{Quadratic cones}

\begin{example}\label{ex:quadraticcone}
Let $h\ge1$ be an integer, put $r=2h$ and $n=r+1$, and set
\begin{equation}\label{eq:quadricexample}
 f(x_1,\ldots,x_r,z)=x_1^2+\cdots+x_r^2.
\end{equation}
Its hypersurface in $\Pj^r$ is reduced and has its unique singular
point at $[0:\cdots:0:1]$. The chart $z=1$ has a nondegenerate
quadratic local equation, so this is an ordinary double point.
Projection onto $[x_1:\cdots:x_r]$ identifies its complement with an
$\A^1$-bundle over
\[
 \Pj^{r-1}\setminus\{x_1^2+\cdots+x_r^2=0\}.
\]
Consequently its Euler characteristic is $e(r,2)=0$.

The affine singular locus is the line $x_1=\cdots=x_r=0$.
At a point on this line, contraction of the free coordinate identifies
the Milnor fibre up to homotopy with that of $\sum_i x_i^2$.
For a small positive target value $\epsilon$, scale $x$ by
$\epsilon^{-1/2}$. The local quadratic fibre becomes
\[
 \left\{x\in\C^r:\ \sum_i x_i^2=1,\ \|x\|<R_0\right\},
 \qquad R_0>1.
\]
Here $\|\cdot\|$ is the Euclidean norm.
Write $x=a+ib$, with $a,b\in\mathbb R^r$.
Then $a\cdot b=0$ and $\|a\|^2=1+\|b\|^2$. Setting
$u=a/\sqrt{1+\|b\|^2}$ identifies this fibre with
\[
 \left\{(u,b):u\in S^{r-1},\ b\perp u,\
                   \|b\|^2<(R_0^2-1)/2\right\}.
\]
Here $S^{r-1}\subset\mathbb R^r$ is the unit sphere; the inverse map is
$(u,b)\mapsto\sqrt{1+\|b\|^2}\,u+ib$.
This is a disc subbundle of the tangent bundle $TS^{r-1}$, and $b\mapsto tb$,
$0\le t\le1$, gives a deformation retraction onto the zero section.
The path $x\mapsto e^{\pi it}x$, $0\le t\le1$, lifts one positive
turn of the target value, so quadratic monodromy is $x\mapsto-x$.
It induces the antipodal map on
$S^{r-1}$, of degree $(-1)^r=1$. Its degree-zero eigenvalue is also
$1$. At the smooth points of the zero fibre the Milnor fibre is
contractible. Thus $\SAT_f(d)$ holds for every $d>1$.

For odd residue characteristic and a quadratic character, integrating
the free coordinate $z$ contributes $1$. Proposition~\ref{prop:gauss}
and the same radial decomposition in $r$ variables give the vanishing
directly. Characters of order not dividing $2$ are handled by dilation.
This family illustrates the zero Euler characteristic branch in every
odd ambient dimension $n\ge3$.
\end{example}

\begin{remark}\label{rem:scope}
At $a=(1,0,\ldots,0)$ in Example~\ref{ex:quadraticcone},
a quadratic character gives $Z_{f,a}=q^{-n}$.
These residue-class constants cancel in the integral over $R^n$.
\end{remark}

\appendix
\section{Arithmetic certificate}\label{app:certificate}

The Python~3 program below checks the normalization, parity, and
finite-field sums in \eqref{eq:shell} and \eqref{eq:fullGauss}.
It uses only the standard library. The preceding proofs establish
the identities for all parameters in their stated ranges.
The Euler calculation is checked for $2\le r,m\le12$.

For an odd prime $p$ and $q=p^2$, encode $a+bu$ in
$\F_p[u]/(u^2-\nu)$ by the integer $a+pb$, where
$0\le a,b<p$ and $\nu$ is a nonsquare in $\F_p$.
The polynomial $u^2-\nu$ has no root in $\F_p$, so the quotient is a field.
The count array is the distribution of the values of a diagonal
quadratic form. It is calculated by convolution, with an independent
enumeration check in dimensions at most $4$. Both determinant square
classes are included. Odd dimensions check the nonzero formula
\eqref{eq:quadraticodd} as well as the even-dimensional vanishing.
The table lists all forty character sums. Each pair gives the values
for square and nonsquare determinants, in that order.
\[
\begin{array}{c|ccccc}
q\backslash r&1&2&3&4&6\\ \hline
3&(2,-2)&(0,0)&(-6,6)&(0,0)&(0,0)\\
5&(4,-4)&(0,0)&(20,-20)&(0,0)&(0,0)\\
7&(6,-6)&(0,0)&(-42,42)&(0,0)&(0,0)\\
9&(8,-8)&(0,0)&(72,-72)&(0,0)&(0,0)
\end{array}
\]

The final six checks use the ordinary germ
$g(y)=\sum_i(y_i^2+y_i^3)$ on $p\Z_p^r$, where $\Z_p$ is the
ring of $p$-adic integers. Write $v_p$ for the valuation with $v_p(p)=1$.
At precision $M\ge1$, the entry indexed by $0\le v<M$ is
\[
 \sum_{\substack{y\in(p\Z/p^M\Z)^r\\v_p(g(y))=v}}
       \eta\bigl(p^{-v}g(y)\bmod p\bigr).
\]
For $v<M$, the summand is independent of the integral lifts of $y$.
Multiplying this integer by $p^{-Mr}$ gives the exact coefficient of
$T^v$ in the integral. Terms with $g(y)\equiv0\pmod{p^M}$ are
unresolved at that precision and do not enter these coefficients.
Writing $S=\sum_{a\in\F_p^r}\eta(\sum_i a_i^2)$, formula
\eqref{eq:shell} predicts the integer count
\[
p^{Mr}S p^{-r(j+1)}=S p^{r(M-j-1)}
\quad\text{at }v=2j<M,\qquad j\ge1,
\]
and zero at all other resolved valuations. The program computes $S$
independently by enumeration. The three even-dimensional cases test
vanishing; the three odd-dimensional cases give nonzero controls.
The nonzero counts are
\[
\begin{array}{c|c|c|r}
(p,r,M)&S&v&\text{count}\\ \hline
(3,3,5)&-6&2&-6\cdot3^9=-118098\\
(3,3,5)&-6&4&-6\cdot3^6=-4374\\
(5,3,3)&20&2&20\cdot5^3=2500\\
(7,3,3)&-42&2&-42\cdot7^3=-14406
\end{array}
\]
The first two rows test the measure factor at two radial shells.

\Needspace{18\baselineskip}
% CERTIFICATE_BEGIN
\begin{lstlisting}
"""Exact checks for the identities in Holomorphy for homogeneous polynomials.

Run with Python 3. No input files or third-party packages are required.
The all-parameter proofs are in the article; this script checks specializations.
"""
from itertools import product
from math import comb


def finite_field(p, degree):
    assert degree in (1, 2)
    q = p ** degree
    nu = 0
    if degree == 2:
        nu = next(a for a in range(2, p)
                  if pow(a, (p - 1) // 2, p) == p - 1)

    def add(x, y):
        if degree == 1:
            return (x + y) % p
        return ((x % p + y % p) % p
                + p * ((x // p + y // p) % p))

    def mul(x, y):
        if degree == 1:
            return x * y % p
        a, b = x % p, x // p
        c, d = y % p, y // p
        return ((a * c + nu * b * d) % p
                + p * ((a * d + b * c) % p))

    def power(x, e):
        ans = 1
        while e:
            if e & 1:
                ans = mul(ans, x)
            x = mul(x, x)
            e //= 2
        return ans

    def eta(x):
        if x == 0:
            return 0
        a = power(x, (q - 1) // 2)
        assert a in (1, p - 1)
        return 1 if a == 1 else -1

    assert all(power(x, q - 1) == 1 for x in range(1, q))
    return q, add, mul, eta


def quadratic_counts(q, add, mul, coefficients):
    counts = [0] * q
    counts[0] = 1
    for a in coefficients:
        nxt = [0] * q
        for value, count in enumerate(counts):
            for x in range(q):
                y = add(value, mul(a, mul(x, x)))
                nxt[y] += count
        counts = nxt
    return counts


def direct_counts(q, add, mul, coefficients):
    counts = [0] * q
    for vector in product(range(q), repeat=len(coefficients)):
        value = 0
        for a, x in zip(coefficients, vector):
            value = add(value, mul(a, mul(x, x)))
        counts[value] += 1
    return counts


def contact_sums(p, r, precision):
    modulus = p ** precision
    sums = [0] * precision
    for vector in product(range(0, modulus, p), repeat=r):
        value = sum(x * x + x ** 3 for x in vector) % modulus
        if value == 0:
            continue
        valuation = 0
        while value % p == 0:
            value //= p
            valuation += 1
        residue = pow(value % p, (p - 1) // 2, p)
        sums[valuation] += 1 if residue == 1 else -1
    return sums


def main():
    euler_checks = 0
    for r in range(2, 13):
        for m in range(2, 13):
            hypersurface = m * sum(
                comb(r, j) * (-m) ** (r - 2 - j)
                for j in range(r - 1))
            numerator = 1 - (1 - m) ** r
            assert numerator % m == 0
            e = numerator // m
            assert r - hypersurface == e
            assert (e == 0) == (m == 2 and r % 2 == 0)
            euler_checks += 1
    print("Euler identities:", euler_checks, "checked")

    total = 0
    for p, degree in ((3, 1), (5, 1), (7, 1), (3, 2)):
        q, add, mul, eta = finite_field(p, degree)
        nonsquare = next(a for a in range(1, q) if eta(a) == -1)
        for r in (1, 2, 3, 4, 6):
            for last in (1, nonsquare):
                coefficients = [1] * (r - 1) + [last]
                counts = quadratic_counts(q, add, mul, coefficients)
                assert sum(counts) == q ** r
                if r <= 4:
                    assert counts == direct_counts(q, add, mul,
                                                   coefficients)
                value = sum(eta(a) * counts[a] for a in range(q))
                expected = 0
                if r % 2:
                    h = (r - 1) // 2
                    expected = eta(last) * eta(p - 1) ** h
                    expected *= q ** h * (q - 1)
                assert value == expected
                total += 1
        print("Finite field q=" + str(q) + ": 10 quadratic forms checked")
    print("Quadratic checks:", total, "passed")

    cases = ((3, 2, 4), (3, 4, 4), (5, 2, 3),
             (3, 3, 5), (5, 3, 3), (7, 3, 3))
    for p, r, precision in cases:
        sums = contact_sums(p, r, precision)
        q, add, mul, eta = finite_field(p, 1)
        counts = direct_counts(q, add, mul, [1] * r)
        leading_sum = sum(eta(a) * counts[a] for a in range(q))
        expected = [0] * precision
        for j in range(1, (precision - 1) // 2 + 1):
            expected[2 * j] = (leading_sum
                * p ** (r * (precision - j - 1)))
        assert sums == expected
        print("Ordinary germ p=" + str(p) + ", r=" + str(r)
              + ", precision=" + str(precision) + ":", sums)
    print("All exact checks passed.")


if __name__ == "__main__":
    main()
\end{lstlisting}
% CERTIFICATE_END

\Needspace{18\baselineskip}
The complete output is:
\begin{lstlisting}[language={}]
Euler identities: 121 checked
Finite field q=3: 10 quadratic forms checked
Finite field q=5: 10 quadratic forms checked
Finite field q=7: 10 quadratic forms checked
Finite field q=9: 10 quadratic forms checked
Quadratic checks: 40 passed
Ordinary germ p=3, r=2, precision=4: [0, 0, 0, 0]
Ordinary germ p=3, r=4, precision=4: [0, 0, 0, 0]
Ordinary germ p=5, r=2, precision=3: [0, 0, 0]
Ordinary germ p=3, r=3, precision=5: [0, 0, -118098, 0, -4374]
Ordinary germ p=5, r=3, precision=3: [0, 0, 2500]
Ordinary germ p=7, r=3, precision=3: [0, 0, -14406]
All exact checks passed.
\end{lstlisting}

\Needspace{18\baselineskip}

\end{document}